\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\ML}{\operatorname{ML}}
\title{A counterexample to a lit-only sigma-game conjecture}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{First published October 23, 2026; this version October 27, 2026 (v4)\\[2pt]
\small Zenodo archive (Lean development in \texttt{lean}, \texttt{checks}, \texttt{data}): \url{https://doi.org/10.5281/zenodo.23709807}}
\hypersetup{pdfauthor={Peter Graham},pdftitle={A counterexample to a lit-only sigma-game conjecture}}
\begin{document}
\maketitle
\begin{abstract}
A move in the sigma-game toggles the neighbors of a vertex; the lit-only
game permits such a move only at a lit vertex. The gap for a
graph is the largest difference, over starting configurations, between
the minimum numbers of lights attainable in these two games.
Goldwasser, Wang and Wu conjectured that a connected graph on $n$ vertices
with gap greater than $n/2$ must be complete $m$-partite for
$m\equiv3\pmod4$. We refute their Conjecture~5, published in 2011.
The complement of the disjoint union of a six-cycle and an isolated vertex has a starting
configuration reducible to zero lights by regular moves but to no fewer
than four by lit-only moves. Its lit-only orbit has three configuration
types. Replacing every vertex by $m$ independent copies gives connected
graphs on $7m$ vertices that are not complete multipartite, with a uniform
starting configuration having minimum light numbers $0$ and $4m$.
The counterexample and this family are proved in Lean from the definitions.
\end{abstract}

\noindent The proofs, the Lean formalization, the certificate checkers and the text were produced by AI models (from OpenAI and Anthropic), working under the author's direction.

\section{Introduction}
We define the gap between the two games, state the conjecture about large
gaps, and give a counterexample.
A configuration on a finite undirected graph $G$ assigns to each vertex
either ON (lit) or OFF (dark). Its weight is the number of lit vertices.
A regular move at a vertex toggles all its
neighbors. A lit-only move makes the same change only if the played
vertex is ON. Loops are allowed in the source convention: the played
vertex is its own neighbor exactly when it has a loop. Moves at dark
vertices do nothing in the lit-only game and may be omitted.

For a starting configuration $x$, let $\ML_G(x)$ be the least number of
lit vertices attainable by regular moves, and let $\ML_G^*(x)$ be the
corresponding lit-only minimum. These minima include the empty sequence
of moves. Following Goldwasser, Wang and Wu~\cite{GWW}, define
\[
 \mathcal D(G)=\max_x\bigl(\ML_G^*(x)-\ML_G(x)\bigr).
\]
Both minima in each difference use the same starting configuration.

\begin{theorem}\label{thm:main}
Let $G$ be the complement of the disjoint union of the six-cycle
$0,1,2,3,4,5,0$ and the isolated vertex $6$. Let $x$ have lit vertices
$\{0,1,3,4\}$. Then
\[
 \ML_G(x)=0,\qquad \ML_G^*(x)=4,\qquad
 \mathcal D(G)\geq4>\frac72.
\]
The graph $G$ is connected and is not complete multipartite.
\end{theorem}

\begin{theorem}\label{thm:blowup}
For each integer $m\geq1$, replace every vertex $v$ of $G$ by an independent
fiber $\{(v,i):0\leq i<m\}$, joining all pairs between two fibers exactly
when their base vertices are adjacent. Call the resulting graph $G_m$,
and set $x_m(v,i)=x(v)$. Then
\[
 \ML_{G_m}(x_m)=0,\qquad \ML_{G_m}^*(x_m)=4m,\qquad
 \mathcal D(G_m)\geq4m>\frac{7m}{2}.
\]
Every $G_m$ is connected and is not complete multipartite.
\end{theorem}

The multiplicity in Theorem~\ref{thm:blowup} is independent of the number
of parts in the conjecture below.

A complete $m$-partite graph is loopless, with its vertex set partitioned
into $m$ nonempty parts, two distinct vertices being adjacent exactly when
they lie in different parts. Goldwasser, Wang and Wu's
Conjecture~5~\cite[p.~5]{GWW} starts, ``Let $G$ be a connected graph on
$n$ vertices.'' Its full implication, in mathematical form, is
\[
 \mathcal D(G)>\frac n2
 \quad\Longrightarrow\quad
 \begin{gathered}
 G\text{ is a complete }m\text{-partite graph for some positive integer }m,\\[-2pt]
 m\equiv3\pmod4.
 \end{gathered}
\]
Theorem~\ref{thm:main} contradicts that implication even for a loopless
graph. The conjecture appears in the article published
October~31, 2011~\cite{GWW}.

The contribution is the explicit graph and configuration in
Theorem~\ref{thm:main}, together with a short certificate for the
difference between their minimum light numbers. Goldwasser, Wang and Wu
studied the parameter and posed the
question, supplied the complete multipartite examples motivating it, and
reported earlier theoretical and experimental investigations
\cite[Example~4 and pp.~5--6]{GWW}. Wang and Wu's 2009
preprint~\cite{WW} studies related differences, including a difference
between two graph-wide maxima; that quantity must be distinguished from
$\mathcal D(G)$. Wu and Xiang restated the present implication in their
2019 survey and described prior experiments on lit-only reachability
\cite[Conjecture~3.3 and pp.~10--11 of the author manuscript]{WX}.
Their investigations form the background to the present question.
An outside AI model suggested the three-type description and uniform
blow-up extension proved here.

Hau-wen Huang describes the lit-only orbits of nondegenerate graphs that
are not line graphs and proves that they are 2-lit, with a criterion for
being 1-lit \cite[Theorems~3.1 and~3.2]{Huang}. Our loopless seven-vertex
witness is degenerate: its adjacency matrix over $\mathbb F_2$ has the
all-ones vector in its kernel. It therefore lies outside that class
\cite[Lemma~2.1]{Huang}. No result, code or data from that work is used here.

Nearby algebraic work includes Wu's analysis of lit-only games on line
graphs~\cite{Wu}, and Sj\"ostrand's reachability characterization,
first posted in 2023 and
published in 2025~\cite{Sjostrand}. The argument below does not require
either theory: its essential lower-bound step is to exclude every
lit-only path to a configuration of weight less than four. Exhibiting
some paths alone would not do this. A small set closed under every
allowed move supplies the exclusion.

\subsection*{Proof overview}
Section~\ref{sec:proof} specifies the adjacency lists and the starting
configuration. Two regular moves turn every light off. For the lit-only
game, a closed set contains the starting configuration and has no state
with fewer than four lights. Induction on the length of a move sequence
therefore proves the lower bound, and the starting configuration attains
it. The nonedges $01$ and $12$, together with the edge $02$, show that
nonadjacency fails transitivity and rule out every complete multipartite
graph. For the family, every move from a uniform state projects to a base
move and preserves uniformity; every base move lifts. Weights therefore
scale by $m$. Section~\ref{sec:checks} describes the
Lean proof, the certificate's independent checkers, and their scope.

This work has not yet been reviewed by experts.

\section{The finite certificate}\label{sec:proof}
We give all graph and configuration data needed to prove
Theorem~\ref{thm:main}. Figure~\ref{fig:graph} shows the graph with the
starting lights. Its universal vertex~$6$ makes the graph connected.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9, every node/.style={circle,draw,
  minimum size=6mm,inner sep=0pt}, line width=0.5pt]
\node[fill=blue!25] (v0) at (0,2) {$ 0 $};
\node[fill=blue!25] (v1) at (1.73,1) {$ 1 $};
\node[fill=white] (v2) at (1.73,-1) {$ 2 $};
\node[fill=blue!25] (v3) at (0,-2) {$ 3 $};
\node[fill=blue!25] (v4) at (-1.73,-1) {$ 4 $};
\node[fill=white] (v5) at (-1.73,1) {$ 5 $};
\node[fill=white] (v6) at (0,0) {$ 6 $};
\draw (v0) -- (v2);
\draw (v0) to[bend left=18] (v3);
\draw (v0) -- (v4);
\draw (v0) -- (v6);
\draw (v1) -- (v3);
\draw (v1) to[bend left=18] (v4);
\draw (v1) -- (v5);
\draw (v1) -- (v6);
\draw (v2) -- (v4);
\draw (v2) to[bend left=18] (v5);
\draw (v2) -- (v6);
\draw (v3) -- (v5);
\draw (v3) -- (v6);
\draw (v4) -- (v6);
\draw (v5) -- (v6);
\end{tikzpicture}
\caption{The graph in Theorem~\ref{thm:main}. Filled vertices are ON in
the starting configuration $x$; open vertices are OFF.}
\label{fig:graph}
\end{figure}

For compact exact data, encode a configuration with lit set
$A\subseteq\{0,1,\ldots,6\}$ by the integer $\sum_{i\in A}2^i$.
Thus the starting configuration has code $27=1+2+8+16$.
Write $r_v$ for the code of the neighbor set of vertex $v$.
The adjacency data are
\begin{equation}\label{eq:rows}
 (r_0,r_1,r_2,r_3,r_4,r_5,r_6)
 =(92,120,113,99,71,78,63).
\end{equation}
For example, $r_0=92=4+8+16+64$ means that vertex $0$ has neighbors
$\{2,3,4,6\}$. The rows are symmetric and have no diagonal entries.
Among vertices $0,\ldots,5$, exactly the consecutive cycle pairs are
missing; vertex $6$ is universal. These are precisely the graph in
Theorem~\ref{thm:main}.

Write $a\oplus b$ for bitwise exclusive or of two nonnegative integer
codes. A regular move at $v$ sends $z$ to $z\oplus r_v$.
In particular, the regular moves $0,4$ give
\[
 27\;\xrightarrow{\;0\;}\;27\oplus92=71
 \;\xrightarrow{\;4\;}\;71\oplus71=0.
\]
No configuration has a negative number of lights, so this proves
$\ML_G(x)=0$. The second move in this sequence is unavailable in the
lit-only game, because vertex $4$ is dark in state $71$.

For the lit-only lower bound consider the set of configuration codes
\begin{equation}\label{eq:closed}
 S=\{27,45,54,63,71,78,92,99,113,120\}.
\end{equation}
This set consists exactly of three types, with indices on the outer
cycle interpreted modulo six:
\begin{enumerate}
\item[(A)] The hub is dark and two of the three antipodal pairs
$\{0,3\},\{1,4\},\{2,5\}$ are lit: three states, each of weight four.
\item[(B)] The hub is dark and all six outer vertices are lit: one state,
of weight six.
\item[(C)] The hub is lit and three consecutive outer vertices are lit:
six states, each of weight four.
\end{enumerate}
The initial state is of type (A). Rotations and reflections of the outer
cycle fix the hub and preserve adjacency, hence carry moves to moves.
Rotations carry each representative through every state of its type.
For (A), a rotation by three and the reflection $v\mapsto1-v$ act
transitively on the four lit vertices of the representative
$\{0,1,3,4\}$. For (B), rotations act transitively on its six lit vertices.
For the representative (C) state $\{0,1,2,6\}$, the reflection
$v\mapsto2-v$ exchanges the outer endpoints; the center and hub are
separate cases. These symmetries cover all allowed moves by five cases,
writing $(z,v)\mapsto z'$ for the successor of state $z$ played at $v$:
\[
 (27,0)\mapsto71,\quad (63,0)\mapsto99,\quad
 (71,0)\mapsto27,\quad (71,1)\mapsto63,\quad
 (71,6)\mapsto120.
\]
Their successors have types (C), (C), (A), (B), (C), respectively.
Thus every permitted move stays in $S$; a play at a dark vertex is the
identity. Induction over every finite move sequence confines the
lit-only orbit to $S$, giving $\ML_G^*(x)\geq4$. The initial state has
weight four, so equality holds.

In fact every state of $S$ is attainable. The other two type (A) states,
$45$ and $54$, are reached by the legal move lists $(1,5)$ and $(0,2)$.
From $27$, single moves reach $71,99,120,92$; from $45$, moves $0$ and
$3$ reach $113$ and $78$. These are all six type (C) states. The move
list $(0,1)$ reaches the type (B) state $63$. Consequently $S$ is exactly
the lit-only orbit, and its three-type description proves the claimed
minimum. Together with the regular minimum this gives
$\mathcal D(G)\geq4>7/2$.

Finally, $01$ and $12$ are nonedges of $G$, whereas $02$ is an edge.
In a complete multipartite graph, nonadjacent distinct vertices must lie
in the same part. The two nonedges would put $0,1,2$ in one part, in
contradiction to the edge $02$. Thus $G$ is not complete multipartite.
This completes the proof of Theorem~\ref{thm:main}.

\subsection*{Uniform blow-ups}
We prove Theorem~\ref{thm:blowup} by identifying all configurations
reachable from the uniform initial state. For a base configuration $y$,
write $L_m y$ for its uniform lift, $(L_m y)(v,i)=y(v)$. If $R_v$ is a
regular move at $v$, then for every copy $i$,
\[
 R_{(v,i)}(L_m y)=L_m(R_v y).
\]
Indeed, precisely the fibers of the neighbors of $v$ are toggled, each
in its entirety. The fiber of $v$ is not toggled, since $G$ is loopless.
The played copy is lit exactly when $y(v)$ is lit, so the same identity
holds for lit-only moves, including identity moves at dark vertices.

Induction now projects every finite move list to its base-vertex list,
preserving order, repetitions, and lit-only legality at every step.
Conversely, every base list lifts by playing copy $0$ of each vertex;
this copy exists because $m\geq1$. Thus the configurations reachable
from $x_m=L_mx$ in either game are exactly the uniform lifts of those
reachable from $x$ in that game. Each lit base vertex contributes exactly
$m$ lit copies, so $|L_my|=m|y|$. The two minima are therefore $0$ and
$4m$, with the empty sequence attaining the latter and the lifted moves
$0,4$ attaining the former. The same-start difference proves
$\mathcal D(G_m)\geq4m>7m/2$.

Every outer copy is adjacent to copy $0$ of the hub. Every hub copy is
adjacent to copy $0$ of vertex $0$, which is adjacent to copy $0$ of the
hub. These paths prove connectedness. The first copies of vertices
$0,1,2$ remain distinct and induce the nonedges $01,12$ and the edge
$02$. The same part-membership contradiction as before excludes every
complete multipartition. This completes Theorem~\ref{thm:blowup}.

\section{Formalization, computational checks and scope}\label{sec:checks}
The Lean project in \path{lean/} proves Theorem~\ref{thm:main} from the
game definitions, including the induction over arbitrary finite move
sequences. The theorem \texttt{LitOnlySigma.counterexample} proves the
graph's symmetry and connectivity, the two same-start minima, failure
of every complete multipartition, and the negation of Conjecture~5.
The new endpoints \texttt{LitOnlySigma.three\_type\_description} and
\texttt{LitOnlySigma.uniform\_blowup} prove the exact three-type orbit
and Theorem~\ref{thm:blowup}, with every hypothesis discharged.
The projection and lifting lemmas quantify over arbitrary finite move
lists and preserve strict lit-only legality. Weight scaling is proved by
a bijection with the product of the base lit set and the copy set.
The direct refutation is also named \texttt{LitOnlySigma.not\_conjecture5}.
The definitions and their correspondence with the source are given in
\path{lean/Statement.lean} and \path{lean/FAITHFULNESS.md}.

With elan installed, the proof and its axiom guards are checked by
running the following commands from the accompanying folder:
\begin{verbatim}
cd lean
lake exe cache get
lake build
lake env lean Audit.lean
cd ..
\end{verbatim}
The toolchain and dependency manifest pin Lean and Mathlib to version
4.34.0. Finite certificate checks use kernel reduction; the proof imports
no search program or external checker. The build checks the expanded
endpoint types, the graph and starting-configuration descriptions, and
a control showing that deleting state $45$ destroys closure. Its guarded
axiom reports require exactly \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}; an additional axiom or proof hole fails the build.
The audit command replays the axiom check separately. The trusted base is
Lean's kernel and these standard logical foundations, together with the
stated identification of the definitions with the source conjecture.

The accompanying checkers verify the finite certificate used in the
proof. The file \path{data/certificate.json} contains the adjacency
rows~\eqref{eq:rows}, the starting code, the two regular moves, and the
closed set~\eqref{eq:closed}. The public check is
\begin{center}
\texttt{python3 checks/check.py}
\end{center}
It runs two independent exact checkers and corruption controls, and
confirms that the graph illustration and the retained ten-row
regression table agree with the certificate. One checker uses integer bitmasks; the other uses explicit
sets of vertices and symmetric difference, and additionally enumerates
the configurations reachable from the starting state in each game.
Neither checker imports search code. Both reject the corrupted
certificate obtained by deleting state $45$ from~\eqref{eq:closed}.
The entry point needs Python~3.10 or later and only its standard library.
The small finite data
can also be checked directly from~\eqref{eq:rows}. The ten-row table
is retained in \path{data/closure-table.tex} as a regression artifact;
the proof above uses the three configuration types.

The verified finite obligations are the graph's stated adjacency,
connectivity and failure to be complete multipartite; the regular path
to zero; and containment of every allowed successor of every listed
state in the listed set, with its asserted minimum number of lights.
The mathematical passage from closure to all finite lit-only move
sequences is the induction given above, also proved in Lean. The checkers
use exact integer or set operations; there is no numerical approximation.

The result concerns the exhibited starting configuration and its
consequence for the strict-threshold implication. The family theorem concerns uniform initial configurations only. The
stronger statement $\mathcal D(G_m)=4m$ over arbitrary nonuniform
initial configurations remains unproved here. The result asserts neither
minimality of the example nor an exact graph-wide value of
$\mathcal D(G)$, and it does not settle the other light-number or
maximum-degree conjectures in the cited papers.

\end{document}